\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,hmargin=28mm,vmargin=26mm]{geometry}
\usepackage{xcolor}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=black,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={The order of the six-generator free Burnside group of exponent four}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{The order of the six-generator free\\Burnside group of exponent four}

\author{Xulei Sun\thanks{Yale University, \texttt{xulei.sun@yale.edu}.}
\and Ruiyang Hu\thanks{Shanghai Jiao Tong University, \texttt{huruiyang@sjtu.edu.cn}.}}

\date{\today}
\begin{document}
\maketitle
\begin{abstract}
The free Burnside group on six generators of exponent four has order
\(2^{18191}\). We give a computer-assisted proof by two independent
calculations over \(\mathbf F_2\). For the upper bound we collect through
weight six and propagate relations on pairs of consecutive lower central
factors. The construction gives a zero factor in weight seventeen. For
the lower bound we construct an affine representation over a binary
algebra of dimension \(43\,255\). A criterion for the cubic identity on
the generated units proves the fourth-power law on the entire affine
group. Translation coordinates detect the required numbers of independent
commutators, sometimes only after successive weights are considered
together. We also determine the isomorphism type of every lower central factor
and prove that the representation is faithful. The accompanying Lean
formalization uses compiler-backed evaluation for the large finite checks.
\end{abstract}

\section{Introduction}

Let \(B(d,4)\) be the relatively free group of rank \(d\) in the variety
of groups of exponent dividing four. Sanov's finiteness theorem
\cite{Sanov} turns the order problem into a finite one. The difficulty is
to distinguish consequences of the fourth-power law from extra relations
that can enter a proposed finite presentation. The orders in ranks two,
three and four are \(2^{12}\), \(2^{69}\) and \(2^{422}\)
\cite{Tobin,BKW,HN}. Newman and O'Brien
\cite{NO} computed the order \(2^{2728}\) in rank five using power and
conjugation relations. Both calculations below retain commutator terms
beyond the initial homogeneous component.

Write \(F\) for the free group on \(b_0,\ldots,b_5\) and \(F^4\) for the subgroup generated by
fourth powers. This subgroup is normal. Set \(B=F/F^4\) and use the same letters for the
images. Every substitution of the letters in \(B\) defines an endomorphism. An assignment into
any group satisfying \(g^4=1\) extends to a homomorphism from \(B\).

\begin{theorem}\label{thm:order} The group \(B\) has order
\[
                         \boxed{|B(6,4)|=2^{18191}} .
\]
Its nilpotency class is \(16\). With \(\gamma_1=B\), \(\gamma_{i+1}=[\gamma_i,B]\), the first
factor is \(C_4^6\). The other nontrivial factors are elementary abelian with ranks given
below.

{\small\begin{center}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
\toprule
\(i\) & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 \\
\midrule
Rank & 15 & 70 & 280 & 819 & 1449 & 2261 & 2805 & 3130 \\
\bottomrule\end{tabular*}\end{center}}

{\small\begin{center}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
\(i\) & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\
\midrule
Rank & 2925 & 2094 & 1301 & 694 & 245 & 70 & 21 \\
\bottomrule\end{tabular*}\end{center}}

\end{theorem}

At weights \(5\)--\(7\) and \(9\)--\(10\) the lower calculation gives only
the combined translation ranks \(4529\) and \(6055\), respectively.
The five individual ranks follow from equality of the total bounds.

The upper calculation gives \(\gamma_{17}=\gamma_{18}\). The nilpotence
proved below then gives \(\gamma_{17}=1\).

The class agrees with the known value \(3d-2\) of the nilpotency class of
\(B(d,4)\) for \(d\ge3\) \cite{GN,VLZ}. For \(d\ge3\) the rank of
\(\gamma_{3d-3}(B(d,4))\) is \(2\binom{d+1}{3}+\binom{d+1}{2}\)
\cite[6.5.2 and Lemma~6.5.4]{VL93} (see also \cite[Section~5]{NO}), which is
\(91=70+21\) here. Neither fact is used in the proof.

\subsection{Two independent bounds}
We include an elementary finiteness argument following Hall's method
\cite[Chapter~18]{Hall} as presented in \cite[Section~3]{Goh}. The initial collection uses the
central-extension idea in \cite{NO}. The construction of the lower
witness was motivated by cubic operator relations and affine actions
in \cite[Sections~2--3]{ZG}. No previously computed rank, order, class
bound or presentation enters either calculation.

\paragraph{Upper bound.} Sections 2--4 give all the group-theoretic arguments. The finite computation in \texttt{upper.py} is part of the proof. It starts with equations valid in \(B\) modulo a central series and collects only enough consequences to obtain upper bounds. It then works with
\[
                        A_n=\gamma_n/\gamma_{n+2}.
\]
At each step it keeps a spanning list for \(A_n\) in which some entries span the image of
\(\gamma_{n+1}\). It counts only these latter entries at that step. The extra entries can be
redundant.

\paragraph{Lower bound.} Sections 5--7 and \texttt{lower.cpp} give an independent witness. A unital algebra with ideal \(J\) and \(J^{18}=0\) supplies a group of units acting on an additive module. The cubic criterion of Section 5 makes an exponent-four check on the entire group possible using finitely many linear identities and substitutions. Two blocks, \(\gamma_5/\gamma_8\) and \(\gamma_9/\gamma_{11}\), require keeping more than the first nonzero degree of a translation. We evaluate words in the group at the required precision. No inference from a formal Lie algebra to the existence of a group is used.

\paragraph{Computational material.}
Two deterministic programs, supplied with this article as ancillary files,
implement the finite calculations. Section~8 describes how to reproduce
them. In the upper calculation only soundness of the generated relations
is required. In the lower calculation the routines that propose the
algebra and select words can be treated as untrusted. Their outputs are
checked directly. Section~\ref{sec:lean} describes the accompanying
formalization and the trust assumptions for its finite computations.

\section{Elementary group facts}

\subsection{Finiteness}

Let \(G\) satisfy \(g^4=1\) and suppose \(H\le G\) is finite with \(t^2\in H\). Every element
of \(\langle H,t\rangle\) is an alternating product of elements of \(H\) and copies of \(t\),
since \(t^{-1}=t t^2\). Minimize the number of copies of \(t\). In a product with at least two
copies write \(s_1,\ldots,s_m\) for the interior elements of \(H\), in order.

For \(s\in H\), the identity \((ts)^4=1\) gives
\[
       tst=s^{-1}t^{-1}s^{-1}t^{-1}s^{-1}
           =s^{-1}t(t^2s^{-1}t^2)t s^{-1}.
\]
In a segment \(h\,t\,s\,t\,k\) this changes the three \(H\)-coefficients
to \(hs^{-1},\,t^2s^{-1}t^2,\,s^{-1}k\), preserving both copies of \(t\).
At the ends of the word an absent coefficient means \(1\).
Define bijections \(f_i(h)=s_i h^{-1}\) of \(H\). If \(m\ge |H|\), two of the
\(m+1\) values \((f_1\circ\cdots\circ f_j)(1)\), including the empty composition, coincide.
Cancelling their common prefix gives
\[
                  (f_i\circ\cdots\circ f_j)(1)=1
                  \qquad (1\le i\le j\le m).
\]
Make the replacements at positions \(j,j-1,\ldots,i+1\), using the current coefficient each
time. Moving from right to left, we may disregard changes to the interior
and following coefficients after each replacement. The next coefficient on the
left becomes its original value times the inverse of the current one. Thus the coefficient at \(i\) becomes \(1\). If \(i=j\) this already
holds. Replacing \(t1t\) by \(t^2\in H\) contradicts minimality. Hence there are at most
\(|H|\) copies of \(t\), and \(\langle H,t\rangle\) is finite.

Starting with the trivial subgroup, adjoin the square of each generator and then the generator.
This proves that \(B\) is finite. If an odd prime \(p\) divided its order, cyclic rotation of
the \(|B|^{p-1}\) ordered \(p\)-tuples of product one would have a number of fixed points
divisible by \(p\). Only the constant identity tuple is fixed, since \(g^p=g^4=1\) implies
\(g=1\). Thus \(B\) is a finite \(2\)-group. Noncentral conjugacy classes have even size, so
every nontrivial such group has nontrivial center. Induction on the quotient by the center
gives nilpotence.

\subsection{Commutators}

For any group use \(u^v=v^{-1}uv\), \([u,v]=u^{-1}u^v\), left-normed iterated commutators, and
the lower central series \(\gamma_i\) of that group. Direct multiplication gives
\[
 [uv,w]=[u,w]^v[v,w],\qquad [u,vw]=[u,w][u,v]^w.
 \tag{1}
\]
We recall why \([\gamma_i,\gamma_j]\le\gamma_{i+j}\). The Hall--Witt identity is
\[
 [[a,b^{-1}],c]^b\,[[b,c^{-1}],a]^c\,[[c,a^{-1}],b]^a=1 .
\]
Indeed the first factor is \(a^{-1}b^{-1}ac^{-1}a^{-1}bab^{-1}cb\), and the product with its
two cyclic translates cancels. Induct on \(j\) for all \(i\) simultaneously, starting with
\(j=1\). For \(j>1\), take \(a\in\gamma_{j-1}\), \(b\in G\), \(c\in\gamma_i\). The last two
factors are trivial modulo \(\gamma_{i+j}\) by induction. So is the first, and the elements
\([a,b^{-1}]\) generate \(\gamma_j\).

Write \(L_i=\gamma_i/\gamma_{i+1}\). Formula (1) now gives well-defined biadditive brackets
\(L_i\times L_j\to L_{i+j}\), since higher corrections and conjugations disappear there.
Interchange gives antisymmetry and Hall--Witt modulo the next weight gives Jacobi, the inverses
in its three terms contributing a common minus sign. By induction each \(L_i\) is generated by
the length-\(i\) simple commutators on any generating list.

\subsection{Squares}

Suppose the group has exponent dividing four. In the class-two quotient, moving \(v\) past
\(u\) in \((uv)^4\) gives \([v,u]^6=1\). Its fourth power is also trivial. Thus \(L_2\) has
exponent dividing two and biadditivity gives the same property for all \(L_i\), \(i\ge2\). In
particular, \([a,b^2]=[a,b]^2[a,b,b]\) implies
\[
                        [\gamma_j,G^2]\le\gamma_{j+2}
                        \qquad(j\ge1),
\]
where \(G^2\) denotes the subgroup generated by squares.

\begin{lemma}\label{lem:two} For every \(n\ge2\), \(\gamma_n^2\le\gamma_{n+2}\). In particular \(A_n=\gamma_n/\gamma_{n+2}\) is a vector space over \(\mathbf F_2\).

\end{lemma}
\begin{proof} Work first modulo \(\gamma_4\). By the previous calculation \([G^2,G]\le\gamma_3\), which is central here and has exponent dividing two. Consequently \([G^2,G^2]=1\) here, by (1). Put \(c=[v,u]\). In
\[
                 (uv)^2=u^2v^2 c^v
\]
the first two factors commute and are involutions or trivial. They commute with \(c^v\) because
\([\gamma_2,G^2]\le\gamma_4\). Squaring gives \(c^2=1\) in this quotient. Since \(\gamma_2\) is
abelian modulo \(\gamma_4\), this proves the first case.

For \(n\ge3\) take \(u\in\gamma_{n-1}\). By induction \(u^2\in\gamma_{n+1}\), so
\[
  1\equiv [u^2,x]=[u,x]^u[u,x]\equiv[u,x]^2
                              \pmod{\gamma_{n+2}} .
\]
The last congruence uses \(2n-1\ge n+2\). These brackets generate \(\gamma_n\), abelian modulo
\(\gamma_{n+2}\) since \(2n\ge n+2\). This proves the lemma.
\end{proof}

\subsection{The first two weights}

Use \(P_1=G\), \(P_2=G^2\), \(P_i=\gamma_i\) for \(i\ge3\). The quotient by \(G^2\) has
exponent dividing two and is abelian. Thus \(\gamma_2\le P_2\). Modulo \(\gamma_3\) squares are
central of order at most two. The inclusions already proved give
\[
   [P_i,P_j]\le P_{i+j},\qquad P_i^2\le P_{i+1}.
   \tag{2}
\]
In particular, \(P_c/P_{c+1}\) is central in \(G/P_{c+1}\) and elementary abelian. For \(B\),
the universal property gives \(B/\gamma_2=C_4^6\) and \(B/P_2=C_2^6\). Indeed these quotients
are generated by the six indicated elements, and mapping them onto the independent coordinate
generators gives the reverse bounds. Modulo \(\gamma_3\), the formula for \((uv)^2\) above
shows that \(P_2/P_3\) is spanned by six generator squares and fifteen pair commutators. Thus
the first two contributions have the same upper bound \(6+21=12+15\) in the two conventions.
Whether all fifteen commutators are needed will follow independently from Section 7.

\section{The initial upper calculation}

\subsection{The invariant}

From now through Section 4 take \(G=B\). A name is an actual word in the six letters. Start
with the six letters of weight one, in order. A square of a letter has weight two and a
left-normed commutator on letters has weight its length. Each name of weight \(i\) lies in
\(P_i\). Call a product with strictly increasing name indices an ordered word, allowing the
empty word. Its use as a representative entails no claim of uniqueness.

At the beginning of step \(c\), for \(2\le c\le6\), we have names \(a_0,\ldots,a_{m-1}\) of
weights \(w_i<c\), ordered by nondecreasing weight. For all \(j\ge i\) define
\[
  r_{ji} =
  \begin{cases}
     a_j^2 & j=i,\\
     [a_j,a_i] & j>i,
  \end{cases}
  \qquad
  d_{ji} =
  \begin{cases}
     w_j+1 & j=i,\\
     w_j+w_i & j>i.
  \end{cases}
\]
We have equations \(r_{ji}=H_{ji}\) modulo \(P_c\), with \(H_{ji}\) an ordered word in weights
at least \(d_{ji}\). An omitted entry is empty. Each name after the initial six is the exact
value of one designated \(r_{ji}\), with that single name as right side. At \(c=2\) the empty
table works by (2).

Lift the equations to \(B/P_{c+1}\). For each pair with \(d_{ji}\le c\) outside the designated
definitions, introduce a distinct symbol \(e_{ji}\). Its value is the actual element
\(H_{ji}^{-1}r_{ji}\) of \(P_c/P_{c+1}\). All other errors are zero, by the definitions or (2).
We calculate with formal binary sums of the symbols. Sending each symbol to its actual value
defines a linear map into the central factor. We need relations in its kernel. We do not need
to find the entire kernel.

\subsection{Getting equations}

Replace \(a_j a_i\), \(j>i\), by \(a_i a_j H_{ji}\) and \(a_i a_i\) by \(H_{ii}\), adding the
corresponding error to a separate accumulator. These replacements preserve the value including
that accumulator. For example, at weight three
\[
                   [b_j^2,b_i]\equiv[b_j,b_i,b_j]\pmod{\gamma_4}
\]
by (1) and Lemma~\ref{lem:two}. Thus a square can contribute to a weight-three commutator.

A decreasing pair can be collected by inserting its right letter into an already ordered
prefix. For a letter \(a_i\), retain the prefix of smaller indices. On passing a later letter
\(a_j\) the new suffix contains \(a_jH_{ji}\), in the original order of the passed letters. A
repeated \(a_i\) gives \(H_{ii}\) before this suffix. The final segment with weights greater
than \(c-w_i\) commutes with \(a_i\) and everything reinserted, by (2). The function
\texttt{Low.collect} leaves this segment in place. A possible second copy of \(a_i\) is always
handled by the square rule.

For termination one can first collect the least name, then repeat on later names. More
generally order positive words recursively. Compare the count of the least letter first and
then, for equal counts, compare the intervening blocks of later letters lexicographically,
including the two outside blocks. Use the same order on each block, starting with the trivial
order for an empty alphabet. This is well founded. Appending a letter strictly increases a word
by induction. A square reduction of the least letter decreases its count. Moving that letter
left shortens the preceding block by its final letter. Rules involving only later letters
decrease one block. Thus ordinary collection terminates. For the optimized insertion one may
also check directly that the rescheduled letters after inserting \(a_i\) all have larger
indices. Each finite insertion therefore terminates by descending induction on \(i\).

Two families supply rows in the kernel.

\textbf{Overlaps.} For \(i\le j\le k\) with \(w_i+w_j+1\le c\), retain the triple if \(k=j\) or \(w_i+w_j+w_k\le c\). Start from \(a_k a_j a_i\) and reduce the left pair first in one copy and the right pair first in another. Finish both collections. Check that their ordered words agree literally. The sum of the two error vectors is a relation by cancellation.

\textbf{Powers.} For each nonempty ordered word on the old names with sum of weights at most \(c\), collect its fourth power. Check that the ordered word is empty. The resulting error vector is a relation by the defining law in \(B\).

All stated checks succeed. Missing other overlaps or powers could weaken an upper bound. They
cannot invalidate the equations just obtained. Neither confluence nor an exponent test on an
abstract presentation is used in this argument.

\subsection{Elimination and the output}

Put the following columns first. At \(c=2\) use the six squares, then the pairs \(j>i\) in
lexicographic order \((j,i)\). At \(c>2\) use the pairs \((j,i)\) in that order with \(a_j\) a
simple commutator of weight \(c-1\) and \(a_i\) an original letter. Put all remaining error
columns afterwards, in lexicographic order. Each first-block column has empty old right side.

Eliminate over \(\mathbf F_2\), always pivoting at the largest occupied index. The nonpivot
columns all belong to the first block, as checked by \texttt{Low.extend}. In index order assign
a new weight-\(c\) name to the actual \(r_{ji}\) for each of them. Since \(H_{ji}\) was empty
these names represent the corresponding errors. By substitution in the pivot rows express each
error as a sum in the new names, and append these names in order to its old right side. The
resulting equations hold modulo \(P_{c+1}\). Equations involving a new name have trivial right
sides by (2). Each designated definition is exact, and the invariant is restored.

At \(c=2\) there are no overlaps. In the class-two calculation each
fourth power gives the zero row. Indeed, the square of an ordered word
is a product of the central square and commutator symbols, all of
which have order dividing two. Thus all \(21\) columns survive in
their original order. With zero-based indexing the letters occupy
positions \(0\)--\(5\) and their squares positions \(6\)--\(11\).
This justifies starting at \texttt{2*D} in \texttt{Low.extend} for \(c>2\).

The new names span \(P_c/P_{c+1}\). At \(c=2\), collecting modulo \(\gamma_3\) shows that
squares of generators and pair commutators suffice. The commutator names span \(L_2\). At each
later step \(L_c\) is spanned by brackets of the preceding commutator names with the six
letters, by biadditivity. Their equations now express them on the new names. This also verifies
the spanning assertion needed for the next section.

\begin{table}[htbp]
\caption{Overlaps and Powers count tests, including zero and dependent rows. First rank is the rank of the overlap rows. Final rank uses both families. New is the number of error columns minus the final rank.}\label{tab:1}
{\small\begin{center}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
\(c\) & Errors & Overlaps & First rank & Powers & Final rank & New \\
\midrule
2 & 21 & 0 & 0 & 21 & 0 & 21 \\
3 & 147 & 56 & 56 & 188 & 77 & 70 \\
4 & 777 & 623 & 441 & 1218 & 497 & 280 \\
5 & 3927 & 4004 & 2521 & 7384 & 3108 & 819 \\
6 & 17136 & 23394 & 12544 & 40628 & 15687 & 1449 \\
\bottomrule\end{tabular*}\end{center}}
\end{table}

Including the first six names gives \(\log_2 |B/\gamma_7|\le2645\).

\section{Propagation through consecutive factors}

\subsection{Operations on the actual sections}

We now use only \(A_n=\gamma_n/\gamma_{n+2}\) for \(n\ge3\). Write these vector spaces
additively. A name in one of them always denotes the class of a specified group word. For a
letter \(x\), bracketing induces
\[
    R_n^x:A_n\longrightarrow A_{n+1},\qquad
    I_n^x:A_n\longrightarrow A_n .
\]
Both send \(u\) to \([u,x]\), with \(I_n^x\) retaining one less weight of precision. Formula
(1) proves linearity, since the conjugation correction has weight at least \(2n+1\ge n+3\).
Changing \(u\) by an element of \(\gamma_{n+2}\) changes its bracket by an element of
\(\gamma_{n+3}\). The image of \(I_n^x\) lies in \(\gamma_{n+1}/\gamma_{n+2}\).

Consider the endomorphisms of \(B\) induced by the cycle of the six letters, deletion of
\(b_0\), and the shear \(b_0\mapsto b_0b_1\). We use \(T\) for any of these, fixing unmentioned
letters. They induce linear maps on each \(A_n\). On brackets with the changed letter, the
shear uses
\[
  T[u,b_0]=[T u,b_1]+[T u,b_0]+[[T u,b_0],b_1]
                       \quad\text{in }A_{n+1}\quad(u\in\gamma_n).
  \tag{3}
\]
This follows from (1). The inner bracket of the last term may be taken in \(A_n\), because the next bracket raises weight.

For \(y=b_0,b_1\) define \(\beta_y\) by \(b_0\mapsto b_0y^2\), with the other letters fixed. On
\(L_n\) for \(n\ge2\) it acts as the identity. Indeed each substitution in a simple bracket
expands by biadditivity, and every changed term has a factor of two. Consequently
\[
  D_n^y:A_n\longrightarrow A_{n+1},\qquad
  u\longmapsto u^{-1}\beta_y(u)\pmod{\gamma_{n+3}}
  \tag{4}
\]
is well defined. A change by a weight-\((n+2)\) element contributes its difference in
\(\gamma_{n+3}\). The conjugation error on products is again in \(\gamma_{2n+1}\), giving
linearity.

\subsection{A difference formula with the square term retained}

\begin{lemma}\label{lem:diff} Suppose \(n\ge4\), \(u\in\gamma_{n-1}\), \(v=u^{-1}\beta_y(u)\in\gamma_n\), and \(x\) is an original letter. In \(A_{n+1}\) we have
\[
 \begin{aligned}
 D_n^y([u,x])={}&[v,x]\\
 &+\mathbf 1_{x=b_0}\big( [u,y,y]+[u,y,y,y]\\
 &\hspace{64pt}+[v,y,y]+[u,x,y,y]\big).
 \end{aligned}                                                    \tag{5}
\]
\end{lemma}
\begin{proof} First we prove
\[
       [u,y]^2\equiv [u,y,y,y]\pmod{\gamma_{n+3}}.                \tag{6}
\]
Every conjugate of \(u\) agrees with \(u\) modulo \(\gamma_n\). Any two such conjugates commute
modulo \(\gamma_{2n-1}\), hence modulo \(\gamma_{n+3}\). On the abelian subgroup generated
there by the \(y\)-conjugates, let \(t\) be conjugation by \(y\), and put \(s=t-1\). Expanding
\((yu)^4=1\) gives
\[
     (1+t+t^2+t^3)u=(4+6s+4s^2+s^3)u=0 .
\]
The group has exponent dividing four, and \(s^3u\) belongs to the elementary abelian last
factor \(\gamma_{n+2}/\gamma_{n+3}\). Thus \(2su=s^3u\), which is (6).

If \(x\ne b_0\), expand \([uv,x]\) and cancel \([u,x]\). The discarded term \([[u,x],v]\) has
weight at least \(2n\). If \(x=b_0\), expand \([uv,xy^2]\) by (1). Besides \([v,x]\), the terms
after cancellation are
\[
                    [u,y^2],\qquad [v,y^2],\qquad [[u,x],y^2].
\]
Indeed \([u,y^2]\in\gamma_{n+1}\), its conjugation by \(v\in\gamma_n\) has no effect at this
precision, and \([[v,x],y^2]\in\gamma_{n+3}\). Reordering these corrections costs weight at
least \(n+3\). For all three terms use \([z,y^2]=[z,y]^2[z,y,y]\). For \(z=v,[u,x]\) the square
vanishes by Lemma~\ref{lem:two}. For \(z=u\) use (6). This proves (5), including the case
\(y=x\).
\end{proof}

\subsection{Lists and relations}

We give the linear construction in detail, since a count of formal commutators alone would not
determine a group order. For \(A_n\) keep a formal binary vector space \(U_n\) on a list of
names and a surjection
\[
                 \pi_n:U_n\longrightarrow A_n.
\]
The first \(t_n\) names represent words of \(\gamma_{n+1}\) whose classes span \(L_{n+1}\)
inside \(A_n\). Call them the deep names. The other \(s_n\) names project to a spanning list in
\(L_n\). No independence condition is imposed.

Form \(C_{n+1}\) with columns \(e(i,x)\), one for each name \(i\) of \(U_n\) and each letter
\(x=b_j\), indexed by \(6i+j\) starting at zero. For a vector \(z\in U_n\) write \(e(z,x)\) for
the corresponding linear combination, taking \(e(i,x)\) when \(z\) is the \(i\)-th unit vector.
Evaluate this column as \([\pi_n z,x]\) in \(A_{n+1}\). This map is onto. The first \(6t_n\)
columns span \(L_{n+2}\), since they are brackets of generators of \(L_{n+1}\) with letters.
Modulo that subspace the remaining columns span \(L_{n+1}\).

A reduction \(M_{n+1}:C_{n+1}\to U_{n+1}\) expresses columns on retained columns. The selection
\(\sigma_{n+1}:U_{n+1}\to C_{n+1}\) returns those representatives. We require
\(M_{n+1}\sigma_{n+1}=1\) and that each column and its expression agree on evaluation. Thus for
every column \(f\) of \(C_n\),
\[
                   f+\sigma_n M_n f                              \tag{7}
\]
evaluates to zero. These relations are available even if the list has hidden dependencies.

We keep representative matrices for \(I_n^x,T\) on \(U_n\) and for \(D_{n-1}^y\) from
\(U_{n-1}\) to \(U_n\). This means the stated maps agree after applying the appropriate
\(\pi\). It suffices that they work on the individual names, by linearity. In what follows a
letter denoting an operation also denotes its representative matrix.

\subsection{Making and closing the new rows}

For \(n\ge4\) and \(f=e(i,x)\in C_n\), where \(i\) is a name of \(U_{n-1}\), put
\[
             v=D_{n-1}^y(i),\qquad u_z=M_n e(i,z).
\]
By (5), the following vector of \(C_{n+1}\) gives \(D_n^y\) on the value of \(f\).
\[
 \widehat D_n^y f=e(v,x)+\mathbf 1_{x=b_0}
                 e\big(u_y+I_n^y(u_y+v+u_x),y\big).               \tag{8}
\]
In particular \(I_n^y u_y\) inside the final bracket represents the square correction (6) after
that last bracket is taken. Apply (8) linearly to (7) for every old column and both \(y\). All
resulting rows vanish on actual evaluation.

On \(C_{n+1}\) the cycle sends \(e(i,b_j)\) to \(e(Ti,b_{j+1\bmod 6})\). Deletion kills columns
ending in \(b_0\) and otherwise applies \(T\) to the first entry. For the shear do the same
substitution in the first entry if \(j\ne0\). When \(j=0\), (3) gives
\[
                e(Ti,b_0)+e(Ti+I_n^{b_0}Ti,b_1).                 \tag{9}
\]
These linear maps take valid relations to valid relations in the new columns. We apply all
three to each newly retained independent row, including rows added in this process. The number
of independent rows is bounded by the number of columns. This procedure terminates.

Eliminate with the largest occupied index as pivot. A pivot in the deep block can involve only
deep columns. Thus the surviving deep columns alone still span \(L_{n+2}\). The other surviving
columns, together with them, span \(A_{n+1}\). Keep them in index order. They define
\(U_{n+1}\), \(\sigma_{n+1}\) and, by back substitution, \(M_{n+1}\). The implementation checks
that every deep column reduces entirely in deep names. This is the step that supplies the new
bound
\[
                         \dim L_{n+2}\le t_{n+1}.
\]
The rank of the generated relations need not be the rank of the entire kernel.

\subsection{Transport and initialization}

On each retained column use (8) on the old side and (9) and its companions on the new side. In
formulas, if \(\widehat T\) is the column map for \(T\), set
\[
 D_n^y=M_{n+1}\widehat D_n^y\sigma_n,\qquad
 T_{n+1}=M_{n+1}\widehat T\sigma_{n+1}.
\]
For a new name with representative \(e(i,z)\) put
\[
             I_{n+1}^x(e(i,z))=M_{n+1}e(I_n^z i,x).
\]
In fact the image of \([i,z]\) one section earlier is \(I_n^z i\). The error in this
representative lies in \(\gamma_{n+2}\) and bracketing places it in \(\gamma_{n+3}\), exactly
as required. The three formulas justify the induction without treating a redundant list as a
basis of a group section.

Start with \(U_3,U_4,U_5\). For \(U_k\) take the Section 3 names of weight \(k+1\) first, then
weight \(k\), preserving order within each. Each of \(M_4,M_5\) is read from the table for
\([a_j,x]\), retaining weights \(k,k+1\) in the target \(U_k\). Exact definitions give the
selections \(\sigma_k\). In particular, the deeper names reduce from columns with deeper first
entry. Read \(I_3^x,I_4^x\) in the same way, projecting to their own sections.

For \(T_3,D_3^y\) substitute in the defining group words and collect through weight five. An
inverse is evaluated by a cube. For \(T_3\) keep weights three and four. For \(D_3^y\) first
multiply the substituted value on the left by the inverse of the old name, then keep weights
four and five. In \texttt{project}, the dictionary \texttt{index[k]} contains
exactly the names of weights \(k,k+1\). The filter discards only weights
above \(k+1\). An index of weight below \(k\) would therefore raise a
\texttt{KeyError} at lookup. Both projections complete successfully.
Compute \(T_4\) by (3) and its companions. Apply the transport formulas to the already
known \(M_5,\sigma_5\) to obtain \(D_4^y,T_5,I_5^x\).

Now begin generating new sections with \(n=5\) in (8). All further inputs are computed at the
preceding steps. The procedure in \texttt{Layer.extend} and \texttt{Layer.connect} stops on an
empty deep list.

\subsection{The upper-bound certificate}

\begin{table}[htbp]
\caption{Each row gives the new section \(A_k\). The columns are the \(6\dim U_{k-1}\) formal brackets. The next two numbers give the rank after (8) on (7) and after closing under the three substitutions. The survivors are split into \(s_k\) other names and \(t_k\) deep names. These are results of binary elimination in \texttt{upper.py}.}\label{tab:2}
{\small\begin{center}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
\(k\) & Columns & Differences & Closed & \(s_k\) & \(t_k\) \\
\midrule
6 & 13608 & 3153 & 9897 & 1450 & 2261 \\
7 & 22266 & 7621 & 17110 & 2351 & 2805 \\
8 & 30936 & 12952 & 24764 & 3042 & 3130 \\
9 & 37032 & 18037 & 30867 & 3240 & 2925 \\
10 & 36990 & 20142 & 31866 & 3030 & 2094 \\
11 & 30744 & 17950 & 27127 & 2316 & 1301 \\
12 & 21702 & 13280 & 19622 & 1386 & 694 \\
13 & 12480 & 7790 & 11515 & 720 & 245 \\
14 & 5790 & 3534 & 5405 & 315 & 70 \\
15 & 2310 & 1353 & 2199 & 90 & 21 \\
16 & 666 & 369 & 645 & 21 & 0 \\
\bottomrule\end{tabular*}\end{center}}
\end{table}

For example \(A_6\) has \(6(819+1449)=13608\) columns. The \(1450\) other survivors exceed the
earlier bound \(1449\) on \(L_6\). We keep all of them for the next step. Only the \(2261\)
deep survivors are added to the previous sum.

The last deep count gives \(L_{17}=0\). By Section 2.1 the lower central series terminates.
Equality of consecutive terms makes all following terms equal, so \(\gamma_{17}=1\). Counting
the initial factors and then weights 7 through 10 and 11 through 16 gives
\[
 \begin{aligned}
 \log_2 |B| &\le (6+21+70+280+819+1449)\\
 &\quad +(2261+2805+3130+2925)\\
 &\quad +(2094+1301+694+245+70+21)\\
 &=2645+11121+4425=18191.
 \end{aligned}                                                   \tag{10}
\]
This completes the upper bound independently of the group constructed below.

\section{A finite test for the cubic identity}

The lower bound uses a different construction. Let \(A=\mathbf F_2 1\oplus J\) be a unital
associative algebra generated by \(X_0,\ldots,X_5\in J\), where \(J\) is an ideal with
\(J^{18}=0\). Put
\[
         x_i=1+X_i,\qquad X=X_0,\qquad H=\langle x_0,\ldots,x_5\rangle .
\]
The \(x_i\) are units by nilpotence of \(J\). No exponent hypothesis on \(H\) is made.

\begin{lemma}[Cubic criterion]\label{lem:cubic} Assume all the following.

\begin{enumerate}

\item \(X^3=0\). Permuting the \(x_i\), inverting \(x_0\) alone and replacing \(x_0\) by \(x_0x_1\) alone induce algebra automorphisms.

\item There is an algebra anti-involution \(a\mapsto a^*\) with \(x_i^*=x_i^{-1}\).

\item For all \(a\in A\), putting \(p=a+a^*\), we have
\[
              XaX^2=X^2aX,\qquad X^2p+XpX+pX^2=0.              \tag{11}
\]
\end{enumerate}
Then \((h-1)^3=0\) for every \(h\in H\).
\end{lemma}

\subsection{Moving a word with odd parity}

We prove Lemma~\ref{lem:cubic} in three steps. The given automorphisms restrict to
automorphisms of \(H\) because the displayed images of the generators generate \(H\). Call a
word odd if at least one exponent sum is odd. The parity condition concerns the written word.
We first show that the value of any odd word can be sent to \(x_0\gamma_9(H)\) by the allowed
automorphisms.

In this section write \(\gamma_i=\gamma_i(H)\) and \(L_i=\gamma_i/\gamma_{i+1}\). We use only
the general facts in Section 2.2 for \(H\). Call an allowed composition IA if it acts
identically on the abelianization of \(H\). It acts identically on every \(L_i\) by generation
and biadditivity. For \(n\ge2\), let \(V_n\subseteq L_n\) consist of classes represented by
\(u\in\gamma_n\) with \(\alpha(x_0)=x_0 u\) for some such IA automorphism. This is a subgroup,
by composition and inversion.

Given distinct \(k,l\) and any \(j\), there is an IA automorphism \(\beta\) fixing all other
letters and taking \(x_j\) to \(x_j[x_k,x_l]\) modulo \(\gamma_3\). If \(j\notin\{k,l\}\),
multiply \(x_j\) on the right by the four successive letters of the commutator. Right
multiplication by another letter and its inverse are available by hypothesis. Left
multiplications follow using inversion of \(x_j\). If \(j=k\), conjugate \(x_j\) by \(x_l\). If
\(j=l\), conjugate \(x_j\) by \(x_k^{-1}\), which gives the stated sign modulo \(\gamma_3\).
These operations in particular give \(V_2=L_2\).

For \(j\ne0\) and \(\alpha(x_0)=x_0u\) as above, function composition gives
\[
       (\alpha^{-1}\beta\alpha)(x_0)
        =x_0\,\alpha^{-1}\big(u^{-1}\beta(u)\big).
\]
The parenthesized difference is in \(\gamma_{n+1}\). Its class in \(L_{n+1}\) depends only on
\(u\) modulo \(\gamma_{n+1}\), because \(\beta\) is IA. On a bracket word it is the sum of the
replacements of one \(x_j\) by \([x_k,x_l]\). Indeed, in a bracket of weights \(r,s\) the
corrections to the inputs have weights at least \(r+1,s+1\). By (1), single corrections enter
additively at weight \(r+s+1\), while a double correction or conjugation error has weight at
least \(r+s+2\). This proves the rule inductively. The final \(\alpha^{-1}\) preserves that
class. Thus the replacement sends \(V_n\) into \(V_{n+1}\).

Inductively \(V_n=L_n\) for \(2\le n\le8\). In a simple bracket of length \(3\le n\le8\), some
\(j\ne0\) occurs at most once, since there are five such letters. In the once case, express the
bracket as a sum of left-normed brackets starting at that occurrence. To do this orient the
subtree containing it to the left by antisymmetry and expand the opposite subtree by
\[
                 [u,[v,w]]=[[u,v],w]-[[u,w],v]
\]
recursively. Now, in either case, replace the first bracket by \(x_j\). If the first two inputs
coincide the summand is already zero. Otherwise this shorter bracket has a unique \(x_j\) and
its class belongs to \(V_{n-1}\). The preceding single replacement restores the desired
bracket, proving the induction.

Each \(x_i^4=1\), by \(X^3=0\) and permutations. In the abelianization, permutations, additions
and inversions on the six exponents modulo four reduce an odd vector to the first unit vector.
Indeed move an odd coordinate first, negate it if necessary, and add multiples of it to clear
the rest. Thus the value of the word can be moved into \(x_0\gamma_2\). For \(n=2,\ldots,8\), a
correction from \(V_n=L_n\) with the opposite class moves \(x_0u\), \(u\in\gamma_n\), into
\(x_0\gamma_{n+1}\), since IA fixes the class of \(u\). This proves the claim.

\subsection{Increments in the ninth term}

Set \(\mathcal T=\{a+a^*:a\in A\}\), a linear space. It is invariant under conjugation by
\(H\), as \(h^*=h^{-1}\) for \(h\in H\). Let \(\mathcal S\) contain the conjugates in \(H\) of
each \(x_i\) and each \(x_ix_j\), \(i\ne j\), and no other elements. Their squares generate
\(H^2\). Indeed these squares generate a normal subgroup, and the quotient has commuting
involutory generators because both \(x_i^2\) and \((x_ix_j)^2\) become trivial.

Each \(y\in\mathcal S\) is obtained from \(x_0\) by algebra automorphisms, including inner
ones. Hence for \(Y=y-1\) we have \(Y^3=0\) and \(YaY^2=Y^2aY\) on \(A\). In particular
\[
       y^2=1+t,\qquad t=Y^2=y+y^{-1}\in\mathcal T\cap J^2,
       \qquad tAt=0 .
\]
The last assertion follows by multiplying the first identity of (11), transported to \(Y\), on the left by \(Y\).

If \(p\in\mathcal T\) satisfies \(pAp=0\), then
\[
                 [1+p,h]=1+p+h^{-1}ph \qquad(h\in H).
\]
Here \(p^2=0\) and the cross product vanishes. The new increment belongs to \(\mathcal T\) and
again annihilates \(A\) between two copies of itself, since each of the four expanded products
contains \(pAp\). Both properties are preserved by conjugation.

Let \(K_2=H^2\), \(K_{i+1}=[K_i,H]\). We have \(\gamma_i\le K_i\) for \(i\ge2\). If \(K_i\) is
generated by a conjugation-invariant set, (1) shows that its commutators with \(H\) generate
\(K_{i+1}\) and form another such set. The inclusion \([1+J^i,1+J]\subseteq1+J^{i+1}\) follows
by multiplying the difference of the two products by units. Starting with the squares above,
each commutation therefore raises the degree of the increments by at least one. We obtain
generators \(1+p\) of \(K_9\) with \(p\in\mathcal T\cap J^9\). Since \(J^9J^9=0\),
multiplication just adds these increments. Every element of \(\gamma_9\) is thus \(1+p\) with
\(p\in\mathcal T\cap J^9\) and \(pAp=0\).

\subsection{Passing from odd words to all words}

For a unit \(g\) define
\[
 F(g)=g^2+g+g^{-1}+1,\qquad E(g,t)=gtg+g^{-1}t+tg^{-1}+t .
\]
Then \(gF(g)=(g-1)^3\). If \(F(g)=0\) and \(tAt=0\), expansion gives
\[
          F(g(1+t))=g^2t+gtg+gt+tg^{-1}=E(g,t).                \tag{12}
\]
Here \(t^2=0\), and \(gtgt=0\) because \(tAt=0\). For \(g=x_0\), using \(x_0^{-1}=1+X+X^2\),
this becomes \(X^2t+XtX+tX^2\). By (11) and Section 5.2, \(F\) vanishes on \(x_0\gamma_9\). The
automorphisms in Section 5.1 preserve the equation \(F=0\), so \(F\) vanishes on every odd
word.

Induct on a product \(h\) of the generating squares of \(H^2\), starting with \(F(1)=0\).
Suppose \(F(h)=0\), take \(y\in\mathcal S\), and put \(t=Y^2\) as above. The previous squares
have even exponent sums, so \(hy\) and \(hy^3\) have odd expressions. Since \(hy(1+t)=hy^3\),
(12) gives \(E(hy,t)=0\). Since \(yt=ty=t\) and \(y^{-1}=1+Y+t\), we have
\[
      E(hy,t)y^{-1}=E(h,t)+Yh^{-1}t+th^{-1}Y=E(h,t)
\]
by the identity for \(Y\). Now (12) gives \(F(hy^2)=0\). These squares are their own inverses.
Every even word lies in \(H^2\), completing the proof of Lemma~\ref{lem:cubic}. \(\square\)

\section{Construction and verification of the algebra}

\subsection{Data of a witness}

The second program, \texttt{lower.cpp}, uses only a labelled binary vector space and twelve
linear operators as its algebra witness. Let \(e\) denote the vector labelled by the empty
word. A label is a word on the digits \(0,\ldots,5\). The operators \(R_i,L_i'\) are proposed
right and left multiplications by \(X_i\). Here the prime distinguishes left multiplication
from a lower central factor. They are given by lists of nonzero positions for each basis image.

The function \texttt{search::candidate} produces these data deterministically. The following
description explains the search. All its choices can be treated as untrusted, since the checks
in Sections 6.2--6.3 use only its final data.

Starting with the empty word, extend by one degree \(t\) at a time through degree 17. Group the
words by support, the set of digits occurring. For a support of size \(s\) perform elimination
on \(\{0,\ldots,s-1\}\) and copy the answers by increasing relabelling. List words \(wX_j\) or
\(X_iw\) with \(w\) an old basis word and the result outside that basis. Give the new degree of
such a product an unknown vector when both its one-letter-shorter prefix and suffix are basis
words. For other products use an old reduction of the nonbasis prefix or suffix. Multiplication
by one further letter discards its unknown component of degree \(t\). Equating the two
expansions of \(X_i w X_j\) supplies binary equations.

For additional rows the program uses the 163 strings in \texttt{samples}. A string represents a
positive word \(g\) in \(1+X_i\). The rows come from expanding \((g-1)^3=(1+g^2)(1+g)\) to the
current precision. Elimination leaves proposed basis words of length \(t\). This mechanism is a
compact specification of the data. There is no need to assert uniqueness of these reductions or
that the selected cubic relations imply all cubic relations.

The final dimension is \(43\,255\). The numbers of basis labels in successive lengths, starting with length zero, are
\[
\begin{gathered}
 1,\ 6,\ 36,\ 175,\ 650,\ 1695,\ 3241,\ 5175,\ 6970,\\
 7570,\ 6830,\ 5230,\ 3219,\ 1575,\ 645,\ 195,\ 36,\ 6 .
\end{gathered}
\]
\subsection{Why the tables define an associative algebra}

The checker verifies three properties directly on the data.

\begin{enumerate}

\item The labels are distinct, in nondecreasing length, from zero to at most 17, with exactly one empty word and all six one-letter words. For each nonempty label its prefix obtained by dropping the last digit is present. Its prefix vector acted on by the right map of the last digit is exactly the given vector.

\item All images are strictly increasing lists of valid indices, each of strictly larger length than the input. Also \(R_i(e)=L_i'(e)\).

\item For each of the 36 pairs, \(R_iL_j'=L_j'R_i\) on every basis vector.

\end{enumerate}

For a noncommutative polynomial \(f\), use \(u f(R)\) to mean application of right operators in
written order, extended by linearity. The first check expresses every \(u\) in the form \(e
f(R)\). Also \(e\) is cyclic for the left operators. In a product starting at \(e\), convert
its first right operator to the corresponding left one and commute it past the other right
operators. Repeating gives the left operators applied in reverse order.

It follows that \(e f(R)=0\) implies \(u f(R)=0\) for every \(u\), by writing \(u\) using left operators and commuting them with \(f(R)\). Thus
\[
                          u\cdot(e f(R))=u f(R)
\]
is well defined. Composition for concatenated words proves associativity and the constant
polynomial gives the unit. The left maps are indeed left multiplications, by their equality
with the right maps on \(e\) and commutation. Identify \(e=1\) and \(X_i=R_i(e)\).

Let \(J\) be the span of the nonempty labels. Then \(J\) is a two-sided ideal. More precisely,
\(J^k\) is the span of labels of length at least \(k\). Products of \(k\) nonempty words raise
length by at least \(k\), and each label of length at least \(k\) is such a product.
Consequently \(J^{18}=0\), and \(X_0,\ldots,X_5\) give a basis of \(J/J^2\).

\subsection{Verification of the algebra identities}

The function \texttt{check::Algebra::verify} checks \(X_0^3=0\). It forms maps \(P\) by
evaluating the basis labels after substitution, starting at \(P(1)=1\). The first four
substitutions are a six-cycle, the swap of the first two digits, inversion of \(x_0\) and
replacement of \(x_0\) by \(x_0x_1\). On \(X_0\) the last two send it respectively to
\[
                     X_0+X_0^2,\qquad X_0+X_1+X_0X_1 .
\]
For each map, every basis element \(u\), and every \(i\), the checker tests
\[
                           P(uX_i)=P(u)P(X_i).
\]
By linearity and induction on the second word this proves multiplicativity. The cycle and swap
generate all permutations, by conjugating the swap to adjacent positions. Hence each
\(X_i^3=0\). All four maps are surjective. In the shear case the algebra generated by the
images contains \(x_1^{-1}=1+X_1+X_1^2\), so it recovers \(x_0\). In the inversion case it
recovers \(x_0\) by cubing \(x_0^{-1}\). Finite dimension gives invertibility.

The fifth substitution reverses words and replaces each \(X_i\) by \(X_i+X_i^2\). The checker
tests \(P(uX_i)=P(X_i)P(u)\) on the same domain. This gives an anti-homomorphism sending each
\(x_i\) to its inverse. Its square fixes the generators, making it the required
anti-involution.

Finally, the two identities (11) are checked on every basis element \(a\). For the first the
program forms \(X a X\) and compares multiplication by \(X\) on the left and right. For the
second it sets \(p=a+P(a)\) with the fifth substitution. Both tests are linear in \(a\). They
therefore hold throughout \(A\).

All these tests succeed on the constructed table. Lemma~\ref{lem:cubic} gives the required
conclusion on the whole subgroup \(H\), including products of arbitrarily many letters. No
assumption on the nilpotency class of the free Burnside group enters this calculation.

\section{The lower bound from an affine group}

\subsection{A homomorphism and its filtration}

Let \(H\) act on the additive group of row vectors \(A^6\) by right multiplication. The semidirect product has law
\[
                 (m,h)(n,g)=(mg+n,hg).
\]
For every \(h\in H\) we have \(1+h+h^2+h^3=(h-1)^3=0\), hence \(h^4=1\). Accordingly
\[
                  (m,h)^4=(m(1+h+h^2+h^3),h^4)=(0,1).
\]
Denote by \(e_i\) the coordinate vectors of \(A^6\), and by \(K\) the subgroup generated by
\(z_i=(e_i,x_i)\). We have an epimorphism \(B\to K\), \(b_i\mapsto z_i\). In this section write
\(\Gamma_i=\gamma_i(K)\). For \(w\in K\) write \(w=(m(w),h(w))\).

For \(w\in\Gamma_k\) we have
\[
                 m(w)\in(J^{k-1})^6,\qquad h(w)-1\in J^k .        \tag{13}
\]
Here \(J^0=A\). The conditions hold for \(k=1\) and define a subgroup for each \(k\). To pass
from \(k\) to \(k+1\), take \(u\in\Gamma_k,v\in K\) and put \(c=[u,v]\). Then
\[
   h(c)-1=h(u)^{-1}h(v)^{-1}\big(h(u)h(v)-h(v)h(u)\big)
       \in J^{k+1}.
\]
From \((vu)c=uv\), in characteristic two,
\[
  m(c)=m(u)(h(v)-1)+m(v)(h(u)-1)+m(vu)(h(c)-1).                 \tag{14}
\]
Thus \(m(c)\in(J^k)^6\), proving (13).

Whenever \(a\le b\le 2a-1\), the translation induces an additive test
\[
      \Gamma_a/\Gamma_{b+1}\longrightarrow (J^{a-1}/J^b)^6,
                   \qquad w\longmapsto m(w)\bmod (J^b)^6 .       \tag{15}
\]
Indeed the cross term in multiplying two elements of \(\Gamma_a\) has degree at least \(2a-1\),
and \(\Gamma_{b+1}\) maps to zero. An image of binary rank \(r\) proves an order of at least
\(2^r\) for this quotient.

\subsection{The first factor}

We can use \(|B/\gamma_2(B)|=4^6\) directly and apply (15) on later factors via the
epimorphism. In fact \(K/\Gamma_2\) itself has order \(4^6\). Constant coordinates \(m\bmod J\)
detect the parity of each exponent. Also \(m(z_i^2)=e_iX_i\), and the translation of a product
of these squares is their sum modulo \(J^2\). By (14), the image of \(\Gamma_2\) modulo \(J^2\)
is spanned by the vectors \(e_iX_j+e_jX_i\) for \(i\ne j\), using generation of the second
factor by pair commutators. These have zero diagonal in the basis \(X_i\bmod J^2\). No nonempty
product of distinct squares can therefore lie in \(\Gamma_2\). The six parities and the six
independent squares give the asserted abelianization.

\subsection{Evaluating higher commutators}

The lower calculation uses actual left-normed commutator words. The string \(i_1\cdots i_k\)
denotes \([z_{i_1},\ldots,z_{i_k}]\). For the precision calculations put
\(w=(m,h)\in\Gamma_k\), \(U=h-1\), \(x=x_i=1+X_i\), and \([w,z_i]=(m',1+U')\). Direct
multiplication gives
\[
 \begin{aligned}
 U'&=h^{-1}x^{-1}(UX_i+X_iU),\\
 m'&=m X_i+e_i(U+hU')+m U'.
 \end{aligned}                                                   \tag{16}
\]
For the second equality use \(m(z_i w)=e_i h+m\) in (14). In particular \(U+hU'=x^{-1}Ux\)
since \(h(1+U')=x^{-1}hx\). The product term \(UU'\) in \(hU'\) has degree at least \(2k+1\).

For a computation keeping \(p\) extra degrees at weight \(k\), store the translation modulo
\(J^{k+p}\) in each coordinate, and the part \(U\) modulo \(J^{k+p+1}\). When passing to weight
\(k+1\) and \(k\ge p+1\), the discarded contributions are controlled by (13). The factor
\(h^{-1}-1\) in the first line costs total degree at least \(2k+1\ge k+p+2\), and the term
\(mU'\) in the second costs at least \(2k\ge k+p+1\).

The terms already omitted in the stored \(U,m\) have no effect at the next precision. The
occurrence of \(U\) in \(UX_i+X_iU\) gains one degree, \(mX_i\) gains one degree, and \(U\) is
known to the next translation precision. Thus the following are the updates used in
\texttt{affine::evaluate}.
\[
 \begin{aligned}
   U'&\equiv x^{-1}(UX_i+X_iU) &&\pmod{J^{k+p+2}},\\
   m'&\equiv mX_i+e_i(U+U') &&\pmod{(J^{k+p+1})^6}.
 \end{aligned}                                                   \tag{17}
\]
Here \(x^{-1}=1+X_i+X_i^2\). All degrees in (17) are relative to the length of the current commutator.

\subsection{The two stages of word testing}

First \texttt{affine::choose} supplies proposed labels. It starts with all words of length two
and separately all words of length three. Thereafter it appends each letter to each retained
label of the previous length. It keeps labels when a translation vector adds a pivot. It uses
\(p=0\) at length two, \(p=2\) at lengths three through five, \(p=1\) at lengths six through
nine, and \(p=0\) thereafter. For this search one can recover \(U=\sum_i X_i m_i\), since both
sides agree on generators and obey the same product rule. Then use \(x^{-1}Ux\) in (16). These
choices determine the test list. Completeness of the search plays no role in the proof.

The second stage, \texttt{affine::verify}, takes only those labels and the checked algebra. For
an interval \([a,b]\) in Table~\ref{tab:3} it evaluates each selected length-\(\ell\) word with
\(a\le\ell\le b\), putting \(p=b-\ell\). This gives \(0\le p\le2\). It starts by expanding the
first \(p+1\) letters as a signed group word using \([u,v]=u^{-1}v^{-1}uv\). A positive letter
multiplies all coordinates on the right by \(x_i\) and then adds \(e_i\) to the translation. A
negative one adds \(e_i\) first and multiplies by \(x_i^{-1}\). The unit component is
propagated separately. From that prefix onward \(k\ge p+1\), so (17) applies at every remaining
letter. At the end \(k=\ell\) and the translation is known modulo \(J^b\), exactly as (15)
requires.

\subsection{The lower-bound certificate}

Pack the six coordinates on the labels of lengths \(a-1,\ldots,b-1\). Eliminate the resulting
binary rows, pivoting on the highest occupied position. The selection stage used the opposite
order. A pivot in the replay certifies another independent vector in the image of (15).

\begin{table}[htbp]
\caption{Each rank bounds \(\log_2|\Gamma_a/\Gamma_{b+1}|\) from below. The last column includes 12 for the abelianization. All intervals satisfy \(b\le2a-1\).}\label{tab:3}
{\small\begin{center}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
\(a\) & \(b\) & Translation rank & Cumulative \\
\midrule
2 & 2 & 15 & 27 \\
3 & 3 & 70 & 97 \\
4 & 4 & 280 & 377 \\
5 & 7 & 4529 & 4906 \\
8 & 8 & 2805 & 7711 \\
9 & 10 & 6055 & 13766 \\
11 & 11 & 2094 & 15860 \\
12 & 12 & 1301 & 17161 \\
13 & 13 & 694 & 17855 \\
14 & 14 & 245 & 18100 \\
15 & 15 & 70 & 18170 \\
16 & 16 & 21 & 18191 \\
\bottomrule\end{tabular*}\end{center}}
\end{table}

The intervals are consecutive and disjoint. Multiplication of indices therefore yields
\[
 \begin{aligned}
  \log_2|K/\Gamma_{17}|
   &\ge 12+15+70+280+4529+2805+6055\\
   &\quad +2094+1301+694+245+70+21\\
   &=13766+4425=18191 .
 \end{aligned}                                                   \tag{18}
\]
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:order}]
The epimorphism onto \(K\) gives \(|B|\ge |K|\ge2^{18191}\). In conjunction with (10), this
proves equality and in fact identifies \(K\) with \(B\). Every individual upper bound must be
attained, since all are bounds on the factors of one terminating series and their sum is exact.
In particular, any strict deficit at one weight inside either combined block
would make the total strictly smaller than (18).
In particular \(|\gamma_{16}|=2^{21}>1\) and \(\gamma_{17}=1\).
\end{proof}

\section{Reproduction and critical audit}

\subsection{Execution}

Directory names refer to the extracted source archive.
The programs \texttt{upper.py} and \texttt{lower.cpp} in \texttt{anc/verification/} form
the computational appendix. They require no network, external mathematical software or supplied
table of ranks. In that directory the calculations can be repeated with

\begin{verbatim}
python3 upper.py
g++ -O3 -std=c++17 lower.cpp -o lower
./lower
\end{verbatim}

We used Python 3.12 and GNU C++ 13.3 on 64-bit Linux. Each program must finish with exit status
zero and produce the full table, including the final line. The directory \texttt{logs/}
contains the corresponding standard outputs. The mathematical calculations use finite words,
index lists, exact integer arithmetic and binary vectors. No numerical tolerance, random rank
estimate or probabilistic identity test is involved.

In the Python program a nonnegative integer encodes a vector by its set bits. Adding a pivot
row is exclusive OR. The largest bit strictly decreases at each reduction. In increasing column
order each pivot can thus be expressed using only already processed columns. This explains
\texttt{Rows.finish}. The C++ checks use either increasing lists of positions, added by
symmetric difference, or vectors of 64-bit blocks with bit zero first. In a row with highest
nonzero block \(j\), exclusive OR with a pivot sharing the leading bit needs only blocks
through \(j\). Every pivot kept by \texttt{check::Span} comes from a computed translation row
by elementary operations. Triangularity gives independence, and each discarded row has reduced
to zero in the span of the pivots.

Running \texttt{python3 replay.py} performs both calculations and checks the arithmetic and
transcripts. Its comparisons take place after execution of the two independent programs.

\subsection{Dependency checks}

\textbf{Finiteness.} The step from a zero factor to a trivial subgroup uses nilpotence proved independently of the rank calculation. No known formula for the class or the derived length enters the propagation. In the lower calculation the number 17 bounds the lengths of the proposed algebra labels. The only truncation assumption there is checked directly from the multiplication tables.

\textbf{Direction of the implications.} The upper calculation imposes identities in \(B\) only. At each step an error symbol has a value in a genuine central factor. Distinct ordered words are never identified on the strength of an assumed normal form. All later substitution matrices are maps on representatives of genuine group elements. Even if some additional relations exist, the computed rows still vanish and the lists still span. The zero in Table~\ref{tab:2} therefore controls the group itself.

\textbf{Coverage of the exponent law.} The lower calculation checks the algebra on a basis and verifies endomorphisms on all products by one letter. Lemma~\ref{lem:cubic} proves the cubic law for all odd words and then for every product of the specified conjugate squares. Together these cases cover every group word. The epimorphism used in (18) consequently has all the defining relations of \(B\) in its kernel at the free-group level.

\textbf{Counting.} The upper calculation counts the six square directions once. The lower calculation starts with \(12\) bits and counts the pair commutators separately. The block comparisons
\[
  4529=819+1449+2261,\qquad 6055=3130+2925
\]
agree with (10). Each comparison is made after both calculations. In particular each block
contributes its rank only once and is never added to its own constituent factors.

\textbf{Supplementary checks.} From \texttt{anc/audit/}, run
\texttt{python3 independent.py upper} and \texttt{python3 independent.py lower}.
The upper check eliminates residual errors in the completed class-six
table and reproduces the higher bounds with a different column order.
The lower check reuses the candidate search, verifies the algebra by left
multiplication on suffixes and recomputes the block ranks. The two main
programs suffice for the proof.

\textbf{An independent calculation.} The result was also checked by a
different method, which is not used above. A consistent power-commutator presentation of lower exponent-\(2\)
class \(16\) with \(18191\) generators, proposed by the ANU \(p\)-quotient
program, was verified directly. A separate checker tested all
\(3\,862\,408\,880\) overlaps within the weight bounds and certified the
exponent law, which gives another proof of \(|B|\ge2^{18191}\).
Central-extension certificates replayed through lower exponent-\(2\) class
\(14\) give \(2^{18100}\) for the order of the corresponding quotient of
\(B\). The ranks of all sixteen factors of the lower exponent-\(2\) central
series agree with those obtained here.

\section{Formal verification}\label{sec:lean}

The directory \texttt{anc/lean/} contains a formalization in Lean~4.28.0
with mathlib. The order proof uses nine compiler-backed Boolean checks.
Faithfulness uses one further check. The Lean kernel checks the deductions
from these computations and relies on the compiler for their results.
The group is the quotient of the free group on \texttt{Fin 6} by the normal closure of the range of
\(w\mapsto w^4\). In the namespace \texttt{Burnside} the main statement reads
\begin{verbatim}
theorem order_B64 : Nat.card (B 6) = 2^18191 :=
  le_antisymm upper lower
\end{verbatim}
Neither inequality assumes any group order, rank or class bound.
Finiteness is proved separately in \texttt{Sanov.lean}. The formal series \texttt{L G i} starts with
\texttt{L G 0} equal to the whole group, so it denotes \(\gamma_{i+1}(G)\).
The declarations \texttt{class\_B64}, \texttt{abEquiv},
\texttt{second\_factor} and \texttt{higher\_factors} give the class and
the isomorphism types in Theorem~\ref{thm:order}.

\subsection{What the finite checks certify}

\paragraph{Upper bound.}
The formal proof starts from the proposed class-six table. For each
nondefining equation of admissible weight let the error be the inverse
of the proposed right side times the actual left side. All these errors
lie in \(\gamma_3\) by the weight checks. If they lie in
\(\gamma_{c+1}\), they are central involutions or trivial modulo
\(\gamma_{c+2}\). The names of weight six are also central of order
dividing two at each such cutoff, for \(2\le c\le5\).
Collection carries these names in separate coordinates. A row contributes to the system only when collection finishes, the
recorded words agree and the separate coordinates cancel. The remaining binary equations have full rank
\(15\,687\) on the errors. Thus the errors lie in \(\gamma_{c+2}\).
Repeating the argument proves the proposed table modulo \(\gamma_7\).
The proof of this implication is \texttt{PC.correct\_six}. In particular,
the initial equations do not require a unique normal form.
The higher calculation checks every reduction against its pivot rows,
including the restriction on the columns that span the deeper factor.
It reaches an empty spanning list for \(\gamma_{17}/\gamma_{18}\).

\paragraph{Lower bound.}
The inputs describe left and right actions on binary coordinates,
the parent and last letter of each proposed basis word, and choices
of group commutators. The proof constructs the ring, proves the
filtration laws and checks the substitutions. It then proves the group
law \(g^4=1\) by Lemma~\ref{lem:cubic}. For each block, the proof tracks
the translation and the acting unit with separate error bounds.
The recorded pivots give a lower bound on the cardinality of a
homomorphic image. Adding a pivot of leading position \(j\) doubles
the number of elements already represented below position \(j\), because
the two sets of representatives differ in bit \(j\). The first three
factors of \(B\) are calculated independently by abelianization and
unitriangular matrix groups.

To verify faithfulness, let \(D_i\) consist of the elements of \(B\)
whose affine images satisfy \(m\in (J^i)^6\) and \(h-1\in J^{i+1}\).
These subgroups contain the kernel. For \(i\le b\le 2i+1\), the translation test
on \(D_i\) modulo \(J^b\) is additive and kills \(D_b\).
The first three steps detect respectively \(6\), \(21\) and \(70\)
independent directions, with squares and pairs counted together in the
second step. The remaining tests give the ranks in
Table~\ref{tab:3} from weight four onwards. Thus
\([B:D_{16}]\ge 2^{18191}\), proving injectivity by the upper bound.
This is \texttt{Model.faithful\_affine}.

\subsection{Reproduction and trust}

In \texttt{anc/lean/}, run the following commands with a Lean toolchain
manager, Python~3 and a C++17 compiler available.
\begin{verbatim}
python3 prepare.py
lake exe cache get
lake build
lake env lean Audit.lean
\end{verbatim}
The first command regenerates missing data from the companion programs.
The checks apply to the decoded data. Neither the data generators nor
the recorded numerical transcripts serve as proof rules.
The large closed Boolean computations use \texttt{Lean.ofReduceBool},
the compiler-backed reduction principle used by
\texttt{native\_decide}. The axiom report for the order theorem lists
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound},
\texttt{Lean.ofReduceBool} and \texttt{Lean.trustCompiler}.
Run \texttt{lake env python3 replay\_modules.py} to replay the 65 proof
modules in separate processes. This uses the same Lean implementation,
so it retains the same compiler trust assumption.

\paragraph{Computational assistance.}
The mathematical arguments, code, and exposition were developed with
OpenAI Codex and the HyProver workflow \cite{HyProver}. Claude (Anthropic)
was used to review the manuscript and the formalization. The independent
calculation described in Section~8 was carried out with OpenAI Codex under
the supervision of Claude. Automated reviews helped identify gaps in
intermediate arguments. The formal proof checks the resulting claims
independently of those reviews. The authors take full responsibility for
the content of this article.

\end{document}